\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb}
\usepackage[left=1.09in,right=1.09in,top=1.04in,bottom=1.04in,headheight=16pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{graphicx,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{102D45}
\definecolor{teal}{HTML}{006764}
\definecolor{muted}{HTML}{445D70}
\definecolor{line}{HTML}{B0C7CB}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdfdisplaydoctitle=true,bookmarksopen=true,
  pdftitle={The Chip-Firing Halting Problem on Eulerian Multigraphs Is in P},
  pdfauthor={aravindkarthigeyan},
  pdfsubject={Bit complexity, exact stabilization and a Lean 4 formalization},
  pdfkeywords={chip-firing, Eulerian multigraphs, polynomial time, Lean 4}]{hyperref}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\vbox{\hbox to \textwidth{\footnotesize\sffamily\color{muted}
    Chip-firing on Eulerian multigraphs\hfill\leftmark\quad\textbf{\thepage}}
    \vskip 5pt\color{line}\hrule height .45pt}}
  \let\@evenhead\@oddhead}
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -.6ex minus -.2ex}{1.45ex plus .3ex}{\normalfont\Large\bfseries\color{ink}}}
\makeatother
\renewcommand{\arraystretch}{1.13}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PT}{\mathsf P}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\one}{\mathbf 1}
\newcommand{\diff}{\partial}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\lean}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\proofurl}{https://github.com/aravindkarthigeyan/eulerian-chip-firing-lean}
\newcommand{\commit}{d7813f8f8907fa3133dbfed295ce4a8c9761a74d}
\newcommand{\modulelink}[2]{\href{\proofurl/blob/\commit/ChipFiring/#1.lean}{\lean{#2}}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{The Chip-Firing Halting Problem on Eulerian Multigraphs Is in P}{start}
\noindent{\fontsize{22.5}{26.4}\selectfont\bfseries\color{ink}The Chip-Firing Halting Problem\\on Eulerian Multigraphs Is in P\par}
\vspace{8pt}
\noindent{\sffamily\small\color{muted}\href{https://github.com/aravindkarthigeyan}{aravindkarthigeyan}
\hfill 26 December 2026\quad\textperiodcentered\quad Preprint\par}
\vspace{7pt}
{\color{teal}\hrule height 1.1pt}
\vspace{12pt}

{\small\noindent\textbf{\color{ink}Abstract.}\enspace
We give a deterministic polynomial-time algorithm for deciding whether
chip-firing halts on an Eulerian directed multigraph with binary arc
multiplicities and binary initial chip counts. This answers Problem~22 of
Hujter, Kiss and T\'othm\'er\'esz and includes the undirected case of
Hujter's Conjecture~1.1. On terminating inputs the algorithm computes the
exact firing vector, run length and stable configuration. On nonterminating
inputs it produces a short certificate. The reduction uses least action to
obtain downward tests on integer differences. The last increments of an
auxiliary process encode infeasibility in a form that permits extremal sign
recovery. The auxiliary process can be exponentially long, but the algorithm
answers each price query with a single local test. We formalize the reduction
and the polynomial-time Turing machine bounds in Lean~4.\par}

\section{The computational question}\label{sec:first}
A vertex with enough chips may send one chip along each outgoing arc.
Does play ever stop? A single binary multiplicity can describe a bundle of
exponentially many arcs. Even on four vertices, writing down the moves of a
terminating play can take exponential time.

\begin{theorem}\label{thm:main}
For a nonempty directed multigraph with equal incoming and outgoing degree
at every vertex, halting and nontermination are in $\PT$. The input is an
explicit matrix of binary multiplicities and a vector of nonnegative binary
piles. On halting inputs the common firing counts, length and final piles
are computable in $\FP$. On the remaining valid inputs a certificate of
nontermination is computable in $\FP$.
\end{theorem}

Hujter, Kiss and T\'othm\'er\'esz~\cite[Problem~22]{hkt} asked this
question after placing halting in $\mathsf{NP}\cap\mathsf{coNP}$. Their
strongly polynomial algorithm decides whether a \emph{specified} target is
reachable. For halting, the stable target is unknown. Hujter~\cite[Conjecture~1.1
and Theorem~1.2]{hujter} treated the undirected problem and proved a
special case with as many chips as edges, counted with multiplicity.

Theorem~\ref{thm:main} applies to symmetric matrices in particular.
Section~\ref{sec:recover} covers signed piles and the literal firing rule,
including degree zero. The bound is polynomial in input bit length. Without
balance, halting is NP-complete even on simple digraphs~\cite{best}.

The key step is to use the same local calculation for both outcomes.
A stabilizing script forces a positive reply at every minimizing index.
When no script exists, the order in which coordinates last change forces a
negative reply under a different choice of hidden costs. Neither choice of
costs needs to be known to the algorithm.

\medskip
\noindent{\small\sffamily\color{muted}Formal proof\quad
\href{\proofurl/tree/\commit}{\texttt{aravindkarthigeyan/eulerian-chip-firing-lean}}\quad
\textperiodcentered\quad \href{\proofurl/tree/\commit}{\texttt{d7813f8f8907}}}

\clearpage
\section{From legal play to inequalities}\label{sec:play}
Write $V=\{0,\ldots,n-1\}$ with $n\ge 1$ and $\N=\{0,1,\ldots\}$.
Let $a_{ij}$ count the arcs from $i$ to $j$, let $d_i=\sum_j a_{ij}$ and
let $c_i$ be the initial pile. A legal firing at $i$ requires $d_i>0$ and
at least $d_i$ chips there. It removes $d_i$ and immediately places
$a_{ij}$ at each $j$, including $i$. A configuration is stable if no firing
is legal. Halting means that a finite legal run reaches a stable configuration.
We allow loops and disconnected graphs. An isolated vertex is inert under
this rule.

\lead{A long play on four vertices}
Consider a variant of the path in Hujter~\cite[Fig.~1]{hujter}. The two
outer bundles each contain $M\ge 1$ undirected edges. The middle edge is
the only connection between them.
\begin{center}
\includegraphics[width=.94\linewidth]{path.pdf}\par
\smallskip
\parbox{.96\linewidth}{\small\color{muted}\textbf{Figure 1.}
Circles show the initial piles. The labels below them count the firings
needed for stabilization. Each undirected edge supplies an arc in each direction.}
\end{center}
After $k$ repetitions of $0,1$ the piles are $(M,M-k,k,0)$. For $k<M$
the next pair of moves is legal. After $M$ pairs a last firing of vertex~0
gives $(0,M,M,0)$, which is stable. Thus $O(\log(M+1))$ input bits
suffice for a play of length $2M+1$.

\begin{lemma}[Least action]\label{lem:least}
A stabilizing run exists if and only if there is $x\in\N^n$ with
\begin{equation}\label{eq:stop}
 c_i+\sum_j a_{ji}x_j < d_i(x_i+1) \qquad (d_i>0).
\end{equation}
In that case every maximal legal run has the coordinatewise least such
vector as its firing counts.
\end{lemma}
\begin{proof}
Fix a solution $x$. Immediately before a first move that would exceed
$x_i$, vertex $i$ has fired $x_i$ times and received at most
$\sum_j a_{ji}x_j$ chips. Inequality~\eqref{eq:stop} leaves it below
threshold. Thus every legal prefix has counts bounded by $x$. A longest
run exists and must be stable. Conversely, the counts of any stabilizing
run satisfy~\eqref{eq:stop} by conservation. Since they are bounded by
every solution, they are least. If no run stabilizes, every prefix admits
a legal extension, so repeatedly choosing the least legal index gives an
infinite run.
\end{proof}

The argument imposes no lower bound on the piles obtained by applying a
candidate $x$ algebraically. Legality follows for the least solution.
This is the least-action principle for abelian systems~\cite{bl,bls,bond}.

\clearpage
\section{A bound with polynomially many bits}\label{sec:bound}
Balance gives $d_i=\sum_j a_{ji}$. Subtracting $d_i x_i$ in
\eqref{eq:stop} and using integrality yields the equivalent system
\begin{equation}\label{eq:row}
 \sum_j a_{ji}(x_j-x_i)\le b_i,\qquad
 b_i=\begin{cases}d_i-1-c_i& d_i>0,\\ 0&d_i=0.\end{cases}
\end{equation}
A zero-degree row is vacuous because its incoming weights also vanish.
At every vertex the row depends only on differences. For
$\diff_i x=(x_j-x_i)_{j\in V}$, write $P_i(\diff_i x)$ for this row.
If $u\le v$ coordinatewise and $P_i(v)$ holds, then $P_i(u)$ holds.
We call this property \emph{downwardness}.

\lead{What one extra chip does}
On the path of Figure~1 change the initial piles to $(M,M+1,0,0)$.
The two end rows of~\eqref{eq:row} imply $x_0\ge x_1+1$ and $x_3\ge x_2$.
The two middle rows would then require
\[
 M+x_2-x_1\le M(x_0-x_1)+x_2-x_1\le -1,\qquad
 x_1-x_2\le M-M(x_3-x_2)\le M.
\]
These inequalities contradict one another. By Lemma~\ref{lem:least}, the extra chip allows
every legal prefix to be extended.

\begin{lemma}[Height bound]\label{lem:height}
Put $H=1+\sum_i(2+|b_i|+\sum_j a_{ji})$.
If \eqref{eq:row} admits a nonnegative integer solution, its least solution
has every coordinate strictly below $H^n$.
\end{lemma}
\begin{proof}
Take the least solution $x$ from Lemma~\ref{lem:least} and let $m=\max_i x_i$.
Suppose $m\ge H^n$. Among the $n$ disjoint intervals
$[H^k,H^{k+1})$, $0\le k<n$, one contains no distance $m-x_i$,
since a maximum contributes distance zero. Write the empty interval as
$[r,Hr)$. Lower by one every coordinate in $S=\{i:m-x_i<r\}$.
The set is nonempty and all these coordinates were positive.

At a center outside $S$ all differences weakly decrease. At a center in
$S$ the terms coming from $S$ are unchanged. If any outside weight is
positive, the new differences are at most $r$ everywhere and at most
$r-Hr$ at that outside index. Its weight is at least one. Hence the new
left side is bounded by
\[
 r\Bigl(\sum_j a_{ji}-H\Bigr)\le -r|b_i|\le b_i .
\]
Every row still holds, contradicting leastness.
\end{proof}

\lead{Writing the bound}
Let $\bits(H)=\lfloor\log_2 H\rfloor+1$. It suffices to test the box
$[0,B]^n\cap\Z^n$ with $B=2^{n\bits(H)}$. This bound needs just
$n\bits(H)+1$ bits, polynomial in the original input length. In particular
every halting run has length at most $nB$. We will use the digits of $B$
in a sequence of comparisons. Iterating through all values up to $B$
would still cost exponential time.

\clearpage
\section{Encoding failure by last increments}\label{sec:last}
The next two sections use only downwardness. Take any family of downward
tests $P_i$ on $\Z^n$ and a binary bound $B\ge 0$. The question is whether
some $x\in[0,B]^n\cap\Z^n$ passes every $P_i(\diff_i x)$. Adjoin a range
condition to each test by setting
\begin{equation}\label{eq:q}
 Q_i(z)=P_i(z)\ \land\ (\forall j,\ z_j\le B).
\end{equation}
The new tests remain downward. Every solution in the box passes them.
Conversely, a vector satisfying the new tests has range at most $B$, so
subtracting its minimum puts it in the box without affecting any difference.

\begin{lemma}[Last increments]\label{lem:last}
Suppose the box is infeasible and let $T=n(B+1)$. There are integers
$1\le x_i\le B+1$ and $1\le t_i\le T$ such that for every $i$,
\begin{equation}\label{eq:last}
 \neg Q_i(L_i),\qquad
 L_{ij}=x_j-x_i+\one[t_j<t_i].
\end{equation}
Here $\one[E]$ equals one when $E$ holds and zero otherwise.
\end{lemma}

\begin{proof}
Start at $y=0$. As long as some entry is zero, increment an index $i$
with $y_i\le B$ for which $Q_i(\diff_i y)$ fails. Such an index exists.
If every coordinate is at most $B$, infeasibility supplies a failed
$P_i$. If some coordinate is larger, any zero entry fails the range test.
Each step increases the sum by one while keeping every entry at most $B+1$.
The process therefore ends within $T$ steps.

Let $x$ be its final vector. Since every entry is positive, the last step
$t_i$ at each coordinate exists. Immediately before step $t_i$ the $i$th
entry is $x_i-1$. Compare the other entries at that moment with their
final values.
\begin{center}
\begin{tabular}{lll}
\toprule
Last update of $j$ & Value just before $t_i$ & Bound on $y_j-y_i$\\
\midrule
Earlier, $t_j<t_i$ & $x_j$ & $x_j-x_i+1$\\
Same, $j=i$ & $x_i-1$ & $0$\\
Later, $t_j>t_i$ & at most $x_j-1$ & $x_j-x_i$\\
\bottomrule
\end{tabular}
\end{center}
Thus $L_i$ dominates the vector at which $Q_i$ failed. Downwardness
implies failure also at $L_i$.
\end{proof}

\lead{Why the order matters}
Keeping only the final differences $x_j-x_i$ can lose one unit of
slack precisely when $j$ changed before $i$. For example, a final tie
$x_j=x_i$ can conceal a difference of one at the failed test.
The indicator in~\eqref{eq:last} restores exactly that unit.

The increment process may take exponentially many steps. Its only role
is to establish existence. The algorithm below will evaluate a single
local test for each query without constructing this history. The ordering
of last steps enters through the rounding of a rational number.

\clearpage
\section{From local tests to sign recovery}\label{sec:sign}
We use the all-active case of OpenAI's extremal sign recovery theorem
\cite{openai,rudich}. The public data are $n\ge1$, an integer $R\ge1$
and a designated index, which we take to be zero. There is a hidden
vector $w\in[0,R]^n\cap\Z^n$ and a hidden sign. A query specifies a
coordinate $i$ and rational prices $p\in\Q^n$. The reply must obey the
corresponding rule for \emph{every} minimizer.
\begin{center}
\begin{tabular}{lll}
\toprule
Sign & Condition at the queried index $i$ & Required answer\\
\midrule
Positive & $w_i+p_i=\min_j(w_j+p_j)$ & Yes\\
Negative & $w_i-p_i=\min_j(w_j-p_j)$ & No\\
\bottomrule
\end{tabular}
\end{center}
Other replies are unrestricted. A fixed deterministic bit program recovers
the sign. Its internal time, including the cost of writing its queries,
is polynomial in $n+\log_2(R+1)$, uniformly over reply strategies.

\begin{prop}\label{prop:reduce}
If the dimension is given in unary, the bound in binary and the downward
tests can be evaluated uniformly in polynomial bit time, bounded
feasibility is in $\PT$.
\end{prop}
\begin{proof}
Set $S=T+1=n(B+1)+1$ and $R=S(B+2)$. For either sign, answer
\begin{equation}\label{eq:reply}
 A(i,p)=Q_i\!\left(\left(\left\lceil \frac{p_i-p_j}{S}
                                      \right\rceil\right)_{j\in V}\right).
\end{equation}
If a solution $x$ in the box exists, let $w_i=Sx_i$. At a minimizer of
$w_i+p_i$ we have $(p_i-p_j)/S\le x_j-x_i$ for every $j$. The right
side is integral, so the inequalities survive rounding up. The answer
is yes by downwardness and~\eqref{eq:q}.

Otherwise take $x,t$ from Lemma~\ref{lem:last} and set
$w_i=S(B+1-x_i)+t_i$. These costs lie in $[0,R]$. At a minimizer of
$w_i-p_i$ we have
\[
 \frac{p_i-p_j}{S}\ \ge\ x_j-x_i+\frac{t_i-t_j}{S}.
\]
The last fraction lies strictly between $-1$ and $1$. Its ceiling is
$\one[t_j<t_i]$, so the rounded query dominates $L_i$ in~\eqref{eq:last}.
The answer is no. Both arguments apply to ties.

The program sees only the replies in~\eqref{eq:reply}. The binary length of $R$ is
$O(\log(n+1)+\log(B+2))$. The internal clock bounds both the number of
queries and their lengths. Each reply uses exact rational arithmetic,
integer division and one test on polynomially many bits. For example, if
$p_i=a/b$ and $p_j=c/d$ with $b,d>0$, the quotient to round is
$(ad-bc)/(Sbd)$. The numerator and denominator have bit lengths linear
in those of the operands. Charging for every reply gives the claimed bound.
\end{proof}

\clearpage
\section{Recovering the exact outcome}\label{sec:recover}
Apply Proposition~\ref{prop:reduce} to the rows~\eqref{eq:row} with the
bound from Lemma~\ref{lem:height}. Each test is a sum of $n$ products of
binary integers. Lemma~\ref{lem:least} gives the decision part of
Theorem~\ref{thm:main}. We now recover the data for both answers using
the same decision procedure.

\lead{The least vector}
If $x,y$ pass the tests, then $z=\min(x,y)$ does too. At each center $j$
choose the vector attaining $z_j$ there. Its other entries only decrease
on passing to $z$. Downwardness proves the claim, so a nonempty set of
solutions in the box has a least element.

To ask whether the least solution has $x_i\le k$, append to the test
at each center $j$ the inequality
\[
                         x_i-x_j\le k .
\]
These extra conditions are downward. A solution with $x_i\le k$ passes
them. Conversely, subtracting the minimum from a solution of the augmented
system makes $x_i\le k$ and keeps the vector in the box. Binary search
uses $O(n\log(B+2))$ decisions to recover the least vector. For chip-firing
this is the actual odometer by Lemmas~\ref{lem:least} and~\ref{lem:height}.
The length and final piles are respectively
\[
             \sum_i x_i,\qquad
             c_i+\sum_j a_{ji}x_j-d_i x_i \quad (i\in V).
\]

\lead{A certificate of nontermination}
For an infeasible box, choose the negative costs $w$ of
Proposition~\ref{prop:reduce}. At $p=w$ every index minimizes $w_i-p_i$.
Thus there is a vector $w\in[0,R]^n\cap\Z^n$ with
\begin{equation}\label{eq:cert}
 \forall i,\quad
 \neg Q_i\!\left(\left(-\left\lfloor\frac{w_j-w_i}{S}\right\rfloor
                           \right)_{j\in V}\right).
\end{equation}
A feasible instance cannot admit such a vector. Its positive costs force
a yes answer somewhere at the very same prices. Each test in
\eqref{eq:cert} is downward in the differences $w_j-w_i$, because both
the negative floor and the outer negation reverse order. We can therefore
apply the least-vector procedure to this new family in the box of radius
$R$. This proves the remaining claim of Theorem~\ref{thm:main}.

\lead{Signed piles}
For initial balances $D_i\in\Z$, suppose firing requires just a balance of
at least $d_i$, even for $d_i=0$. Add
$\ell_i=\max(0,-D_i)+1$ loops and $\ell_i$ chips at vertex $i$.
Every new degree is positive. The offset in each pile persists after every
firing and equals the increase in its threshold. Legal histories correspond
exactly. Subtracting the offsets restores the signed final piles, with
polynomial overhead. For example, an isolated vertex with balance zero
can now fire forever, as can its image with one loop and one chip.
In the ordinary convention of Section~\ref{sec:play} the original isolated
vertex would be inert.

\clearpage
\section{Checking an answer without the search}\label{sec:check}
A certificate checker can avoid extremal sign recovery entirely. For
nontermination it substitutes the proposed nonnegative prices directly
in~\eqref{eq:cert}. Soundness holds even for a vector outside the box used
by the generator, since a positive explanation applies at all prices.

For termination, checking the inequalities alone would accept spurious
counts. Adding the all-ones vector to a solution keeps every difference
unchanged. In Figure~1 the vector \mbox{$(M+2,M+1,1,1)$} satisfies every row
and gives the correct final piles, but its length is four moves too large.

\begin{prop}[Checking leastness]\label{prop:check}
First test all $P_i(\diff_i x)$ for a proposed vector $x\in\N^n$,
rejecting on failure. Set $U_0=\{i:x_i>0\}$ and compute
\begin{equation}\label{eq:peel}
 U_{r+1}=\{i\in U_r:P_i(\diff_i(x-\one_{U_r}))\},
 \qquad 0\le r<n.
\end{equation}
Here $\one_U$ is the indicator vector of $U$. Then $U_n$ is empty if and
only if $x$ is the least nonnegative solution.
\end{prop}
\begin{proof}
The sets shrink. If $U_n$ is nonempty there must have been a round with
no change, hence $U=U_n$ is fixed. The vector $x-\one_U$ is nonnegative.
The fixed-set condition checks every center in $U$, and at the other
centers the differences have only decreased. Thus $x$ is not least.

Conversely, suppose that some nonnegative solution $y$ is smaller in at
least one coordinate. Let $D=\max_j(x_j-y_j)>0$ and
$K=\{j:x_j-y_j=D\}$. Then $K\subseteq U_0$. If $K\subseteq U_r$ and
$i\in K$, every $j\in U_r$ satisfies $x_j-x_i\le y_j-y_i$.
For $j\notin U_r$ the stronger bound $x_j-x_i\le y_j-y_i-1$ follows
from integrality. Consequently
\[
              \diff_i(x-\one_{U_r})\le\diff_i y .
\]
Downwardness keeps $i$ in $U_{r+1}$. Induction gives
$\varnothing\ne K\subseteq U_n$.
\end{proof}

The checker performs at most $n^2$ additional tests. Each test uses
integers of polynomial bit length in the input and certificate. Its answer
includes the encoded stabilization report. Thus a short proof can be checked
even when replaying the moves is prohibitive.

\lead{A numerical example}
With $M=17$, the positive certificate is $(18,17,0,0)$. It certifies
35 firings and final piles $(0,17,17,0)$. For the extra-chip instance,
$(0,1,17S+2,17S+3)$ passes~\eqref{eq:cert}, where $S$ is computed from
that instance. In fact the calculation works for any $M\ge1$.
For $w=(0,1,MS+2,MS+3)$ let $z_{ij}=\lceil(w_i-w_j)/S\rceil$.
Substitution into the four weighted rows gives
\[
 \left(\sum_j a_{ji} z_{ij}\right)_{i=0}^{3}
    =(0,0,M+1,M),\qquad b=(-1,-1,M,M-1).
\]
Each row exceeds its bound by exactly one, so all four answers are no.
This certificate has a short description even as $M$ grows.

\clearpage
\section{What the Lean proof checks}\label{sec:lean}
The \href{\proofurl/tree/\commit}{proof sources} use Lean~4.35.0
and Mathlib. The local library treats complexity as a property of
functions on finite bit strings. In the decision case it supplies one
Boolean function agreeing with the language on every word and a witness
of \lean{Turing.TM2ComputableInPolyTime} with finite stack alphabets.
The input encoding is the identity on words. For functions that output
words, the output encoding is also the identity.

\lead{Encoding and invalid inputs}
The code for $n$ consists of $n-1$ zeroes followed by a one. A field
with payload $u$ is $0^{|u|}1u$. The graph lists $n$ framed rows. Each
row contains a framed initial pile followed by $n$ framed multiplicities.
Natural numbers use least-significant-bit-first binary, with the empty
payload for zero and a final one for positive numbers. Parsing followed by
exact re-encoding checks the whole input, including trailing bits.
Balance is checked separately. Both decision languages reject malformed
or unbalanced words. The stabilizer writes the empty word for those
inputs, a single zero for nontermination and a leading one followed by
the encoded length, counts and final piles for stabilization.

\lead{Closing the oracle computation}
The imported proof of \lean{extremalSignRecovery} comes from the Lean port
in~\cite{rudich}. Its clock covers the search program. The local proof
supplies procedures for building the input and answering queries, including
the signed ceilings in~\eqref{eq:reply}. The oracle elimination and machine
simulation charge for these operations as well. The resulting machine
needs no external oracle.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration in the \lean{ChipFiring} namespace\\
\midrule
Play and inequalities & \modulelink{Balance}{Pile.reduction}\\
Bound on coordinates & \modulelink{Height}{Potential.range_bound}\\
Negative witness & \modulelink{Potential}{Potential.last_certificate}\\
Both price explanations & \modulelink{Prices}{Potential.explains}\\
Closed bit procedure & \modulelink{Machine/Recovery}{Machine.Service.solve}\\
Decision on all words & \modulelink{Halting}{explicit_machine}\\
Stabilization on all words & \modulelink{Stabilization}{explicit_stabilizer}\\
Certificate production & \modulelink{Constructive}{halting_certificates_in_FP}\\
Checker soundness & \modulelink{VerifyWords}{Pile.check_words_sound}\\
Checker completeness & \modulelink{VerifyWords}{Pile.check_generated}\\
Signed halting & \modulelink{Results}{signed_eulerian_halting_in_P}\\
Signed stabilization & \modulelink{Constructive}{signed_stabilization_in_FP}\\
\bottomrule
\end{tabular}
\end{center}
The signed decision proof uses the loop offsets. The signed output proof
uses a dual formulation with borrowing moves. The checker runs directly on pairs of words. The formal proof establishes
the complexity of the decision and output functions and the correctness
of the checker. The running-time analysis of the checking loop in
Section~\ref{sec:check} is a separate mathematical argument.

\clearpage
\section{Reproducibility and provenance}\label{sec:repro}
The \href{\proofurl}{repository} contains the manuscript, verification
scripts and example inputs. The proof snapshot is
\href{\proofurl/tree/\commit}{\texttt{d7813f8f8907}}. Its Lake manifest
pins the upstream libraries. The script \lean{tools/verify.py} rebuilds
the local modules in an empty output directory, checks the axioms of
every local declaration and runs kernel replay. The only permitted
axioms are \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

The path identities are proved for every $M\ge1$ in
\modulelink{Examples/Bottleneck}{Examples.Bottleneck}. Executable tests use
multiplicities through $2^{256}$. A separate Python enumeration compares
certificates against legal play for all 5,256 inputs with at most three
vertices, entries $a_{ij}\in\{0,1\}$ satisfying balance and
$c_i\in\{0,1,2,3\}$. The optional SMT search in the demonstration code
plays no role in the complexity theorem.

\lead{Provenance}
The contributor directed this project. OpenAI Codex produced the
mathematical development, Lean proofs and manuscript with the aid of
Lean and Python. The library builds on the existing formal search and
simulation infrastructure~\cite{openai,rudich}. The independent work of
Mavani and Pflueger~\cite{mavani} formalizes graph chip-firing and
Riemann--Roch. Here the main formal statements concern bit complexity.

\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\end{document}